\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath,microtype}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{182F43}
\definecolor{deep}{HTML}{006660}
\usepackage[colorlinks,linkcolor=deep,citecolor=deep,urlcolor=deep,pdfauthor={K. Hübner},pdftitle={Uniform absolute convergence of high-field expansions for cubic Ising spin correlations}]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{deep}}{\thesubsection}{.65em}{}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathrm d}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\atanh}{\operatorname{arctanh}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\e}{\mathrm e}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexcite}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\newcommand{\doiref}[2]{\href{https://doi.org/#1}{#2}}

\allowdisplaybreaks
\begin{document}
\thispagestyle{plain}
\noindent{\LARGE\color{ink}\bfseries Uniform absolute convergence of high-field\\[3pt]
expansions for cubic Ising spin correlations\par}
\vspace{10pt}
\noindent{\large\bfseries K. H\"ubner}\quad
{\small\href{mailto:k.a.huebner@web.de}{k.a.huebner@web.de}
\quad\textbar\quad
\href{https://orcid.org/0009-0001-6425-9527}{ORCID 0009-0001-6425-9527}}\par
\vspace{10pt}
\begin{abstract}
For the simple-cubic Ising ferromagnet we show that the high-field expansions of spin correlations converge absolutely all the way to zero field at every coupling, including $K_c$. For any fixed bound on the number of spins, the absolute tails tend to zero uniformly in their locations, the coupling and the real field. A two-replica argument bounds the tail after order $N$ by the change from zero field to $\operatorname{arsinh}(N^{-1/2})$ in the magnetization for odd products and in its square for even products, up to constants depending only on the number of spins. We prove matching lower bounds for the corresponding weighted absolute sums. No critical exponents are assumed. For $K<K_c$ we identify the sharp exponential rate for even products in terms of the Lee--Yang edge. For nearest neighbours we also identify how the zero-field truncation error is distributed over the coupling. After normalization by its integral, this error density converges in total variation to the law whose cumulative distribution function is the spontaneous magnetization.
\end{abstract}

\section{The endpoint problem}

Convergence at each nonzero field gives no control of the truncation error as the field vanishes and the coupling approaches its critical value. Can we control this error even when the distances between the spins also tend to infinity?

We consider $\sigma_x\in\{-1,1\}$ on $\Z^3$, with finite-volume weights proportional to
\[
  \exp\left(K\sum_{\{x,y\}:\,\|x-y\|_1=1}\sigma_x\sigma_y
                   +h\sum_x\sigma_x\right),\qquad K\ge0,\quad h\in\R .
\]
Each undirected bond occurs once. For finite $A\subset\Z^3$ put $\sigma_A=\prod_{i\in A}\sigma_i$ and $G_A(K,h)=\la\sigma_A\ra_{K,h}$. For $h\ne0$ the state is unique. Throughout, $G_A(K,0)$ denotes the plus-state limit from positive field. At zero field every translation-invariant Gibbs state has the same even products \cite[Theorem 1]{Rao}. The symmetric state has zero odd products. Write $m=G_{\{0\}}$, $m_+(K)=m(K,0)$ and $K_c=\inf\{K:m_+(K)>0\}$. Set
\begin{equation}\label{coordinates}
 y=\e^{-4K},\qquad s=\sech^2 h,\qquad w=\sqrt{1-s},\qquad
 z=\frac{1-w}{1+w}.
\end{equation}
Thus $w=|\tanh h|$ and $z=\e^{-2|h|}$. Write $g_{A,K}(s)=G_A(K,|h|)$ and $g_{A,K}(0)=1$.

\begin{thm}[Uniform summation for all real fields]\label{main}
There are effectively computable polynomials $C_{A,n}\in\Z[y]$ of degree at most $3n$, with $C_{A,0}=1$, such that
\begin{equation}\label{series}
 g_{A,K}(s)=\sum_{n\ge0} c_{A,n}(K)s^n,\qquad
 c_{A,n}(K)=4^{-n}C_{A,n}(\e^{-4K}).
\end{equation}
For all $h\in\R$, $G_A(K,h)=\varepsilon_A(h)\,g_{A,K}(\sech^2 h)$, where $\varepsilon_A(h)=1$ for $h\ge0$ and $\varepsilon_A(h)=(-1)^{|A|}$ for $h<0$. The sum at $h=0$ gives the plus state. The limit as $h\uparrow0$ gives the minus state.

For fixed $a\ge1$ convergence is uniform jointly over $s\in[0,1]$, $K\ge0$ and $|A|\le a$ with no diameter restriction, hence over all real $h$ with the indicated sign. Moreover,
\[
 \lim_{n\to\infty} n\sup_{K\ge0,\ |A|\le a}|c_{A,n}(K)|=0 .
\]
\end{thm}

The absolute-tail estimate of Theorem~\ref{abs} strengthens ordinary summation to
\[
 \lim_{N\to\infty}\ \sup_{K\ge0,\ |A|\le a}\ \sum_{n>N}|c_{A,n}(K)|=0 .
\]
The supremum is outside the sum. The proof uses the signs of auxiliary series, even for products whose own coefficients change sign. We state Theorem~\ref{main} separately because its complex-analytic proof also gives the individual coefficient estimate. Section~8 describes the Lean proofs of Theorems~\ref{main} and \ref{abs} and their respective hypotheses.

\paragraph{Why uniformity in the coupling matters.}
For a single spin at $h=0$, each partial sum in \eqref{series} is a polynomial in $\e^{-4K}$. Uniform convergence in $K$ therefore forces $m_+(K)$ to be continuous, in particular at $K_c$. Our proof uses this continuity in the other direction. It gives uniform control as the field decreases to zero, which we transfer to the ordinary Taylor sums in Section~\ref{sec:transfer}.

The factor $\varepsilon_A(h)$ is essential even at $K=0$, where $g_{\{0\},0}(s)=\sqrt{1-s}=|\tanh h|$ and $m(0,h)=\tanh h$. Uniform convergence here does not imply analyticity across $h=0$. For $K>K_c$ the magnetization jumps from $-m_+(K)$ to $m_+(K)$.

For a pair of sites at distance $d$, the first $d+1$ coefficients of the connected correlation vanish, counting the constant. Thus a Taylor polynomial of order $N$ for the connected correlation has range less than $N$. The theorem will give uniform approximation by these finite-range functions, even at the critical coupling.

\paragraph{Relation to previous work.}
Analyticity in the field and the large-field expansion go back to Lebowitz and Penrose \cite[\S\S V--VII]{LP}. The zero-free disk comes from Lee--Yang theory \cite{LY,Ruelle}. Newman \cite{Newman} and Simon \cite[Theorems 2.5(b), 2.7 and 3.2]{Simon} give the positive-real ratios and bounds independent of the spin locations. The change to $s$ and the magnetization moment kernel have long been used in this problem \cite{BDM,BBM,Moussa,VTB}. Li, Li, Qi and Sun \cite{LLQS} recently gave a finite arithmetic construction of a convergent pressure series in $(1-y)s/4$ and extracted the spontaneous magnetization from individual moments. In a different expansion, Shen \cite[Theorem A]{Shen} studies automaticity modulo powers of two for fixed spin products in the variables $\tanh K,\tanh h$.

For pairs, the inequalities in earlier work already imply absolute summation. Hou \cite{HouP,HouR} proves coefficient inequalities for $1-G_{\{i,j\}}$ and the connected correlation. In particular his diagonal bound controls the latter uniformly in the separation. Together with continuity and monotonicity of the diagonal tails this also yields uniform pair summation on the compactified coupling interval. We use Hou's sign in Theorem~\ref{integrated}. Theorem~\ref{main} treats arbitrary bounded numbers of marked spins and gives uniform coefficient decay without a sign condition. Corollary~\ref{tv} identifies the limiting distribution in the coupling of the nearest-neighbour error.

Theorem~\ref{abs} uses the classical duplicate variables of Percus and Lebowitz \cite{Percus,Lebowitz}. Hou \cite{HouC} expands products of arbitrary difference insertions by their disagreement components. Combined with \cite{HouP}, this already gives the first sign in \eqref{signs}. The one-site factor on a deletion graph already occurs for two difference marks in Hou's bond derivative and three-point response \cite{HouP,HouC}. We need two further coefficient comparisons involving a symmetric insertion, including a product of two such observables. The second comparison uses a pair on a disjoint union of deletion graphs. These signs allow a recursive reconstruction of the spin products with control of absolute coefficient sums.

Our other argument concerns individual coefficients and ordinary Taylor sums at $s=1$ for spatially specified products. The key use of Simon's comparison is to apply it at the real scale $|w|$ simultaneously to all ratios. Their product at that scale is at most one. Stochastic ordering controls the real endpoint uniformly, and a normal-family argument transfers that control to a sector wide enough for a coefficient contour. Sections~\ref{sec:energy} and \ref{sec:ratio} give, respectively, the differentiated energy series and a way to recover two-point functions from single coefficients. The later rate results are independent of the proof of Theorem~\ref{main}.

\section{Coefficients and comparison in the field}

\subsection{A finite rule with marked sites}
We work first with $h>0$. On a periodic cube of side at least three, let $D$ be the set of minus spins. For a set $B$ of marked sites define
\[
 Z_B(z)=\sum_{D}(-1)^{|B\cap D|}z^{|D|}y^{3|D|-e(D)},
\]
where $e(D)$ is the number of bonds internal to $D$. This is the partition sum with an insertion $\sigma_B$, divided by the all-plus weight, since $|\partial D|=6|D|-2e(D)$. The correlation is $Z_B/Z_\varnothing$. Division at $z=0$ is triangular over $\Z[y]$ and preserves the bound $3n$ on the $y$-degree in order $n$. The formal solution with zero constant term of $z=(s/4)(1+z)^2$ preserves both assertions.

For clarity we record the locality argument. We use the activity recursion of \cite[(3.27)--(3.28)]{LLQS}, based on the deletion identity of Scott and Sokal \cite{SS}, with signs at the marked sites. In the gas of minus spins the activities are $\lambda_i=(-1)^{\mathbf1_{\{i\in B\}}}zy^3$ and the pair factor is $y^{-1}$. On an induced graph $H$ let $R_i$ be the ratio of the occupied and vacant contributions at $i$, including the activity. For $i\notin B$ in the original graph,
\begin{equation}\label{toggle}
 \frac{Z_{B\cup\{i\}}}{Z_B}=\frac{1-R_i}{1+R_i}.
\end{equation}
If $j_1,\ldots,j_k$ are the remaining neighbours of $i$, then
\[
 R_i(H,\lambda)=\lambda_i\prod_{\ell=1}^k
 \frac{1+y^{-1}R_{j_\ell}(H-i,\lambda^{(\ell)})}
      {1+R_{j_\ell}(H-i,\lambda^{(\ell)})}.
\]
Here $\lambda^{(\ell)}$ multiplies the first $\ell-1$ neighbour activities by $y^{-1}$. Indeed, deletion gives a quotient of two partition sums on $H-i$. Change the neighbour activities one at a time and telescope. Every descent costs a power of $z$. For $n\ge1$, the coefficient of order $n$ therefore uses only the graph and marks within distance $n-1$ of the successive insertion sites. For fixed $A,n$ it stabilizes as the torus grows. The Laurent intermediates in this calculation do not affect the polynomial conclusion from the original quotient.

\subsection{Field comparison}
Work on the slit plane $\mathcal D=\C\setminus[1,\infty)$ with $\Re w>0$. Then $|z|<1$. In finite volume the multivariate Lee--Yang theorem gives $Z_B\ne0$ there because each site activity in the spin representation is $z$ or $-z$. Isolating the activity at $i\notin B$, write $Z_B=U+zV$. With the other activities fixed, zero-freeness in the disk implies $U\ne0$ and $|V/U|\le1$. The ratio in \eqref{toggle} is $(U-zV)/(U+zV)$. It has positive real part, is positive on the positive real $w$ axis and equals one at $w=1$.

Write $F_i(w)$ for these ratios in any fixed insertion order. Schwarz--Pick for the right half-plane gives, at a real point $r>0$,
\[
 \left|\frac{F_i(w)-F_i(r)}{F_i(w)+F_i(r)}\right|
       \le \left|\frac{w-r}{w+r}\right|.
\]
Choosing $r=1$ gives bounds on compact subsets of $\mathcal D$ uniform in the volume, $K$ and $|A|\le a$. The thermodynamic limit on the positive-field interval and Vitali's theorem give a holomorphic infinite-volume function on $\mathcal D$. Compact convergence at $s=0$ identifies the stabilized coefficients with its Taylor coefficients.

Now choose $r=|w|$. On $|\arg w|\le\theta<\pi/2$ the right side is at most $q=\tan(\theta/2)$. Multiply the bounds for all insertions in the same finite volume and then pass to the limit. For $0<r\le1$ this gives
\begin{equation}\label{moving}
 |g_{A,K}(1-w^2)|\le
 \left(\frac{1+q}{1-q}\right)^{|A|}g_{A,K}(1-r^2)
 \le \left(\frac{1+q}{1-q}\right)^a.
\end{equation}
Retaining the real product before estimating it avoids a loss as $r\downarrow0$.

\section{Uniform transfer to the endpoint}\label{sec:transfer}

The positive-field state decreases stochastically to the plus state as $h\downarrow0$. This follows from monotonicity and maximality of the zero-field plus state. Couple the two configurations in this order on $A$. The probability of disagreement at each site is $(m(K,h)-m_+(K))/2$. A union bound gives
\begin{equation}\label{couple}
 |G_A(K,h)-G_A(K,0)|\le a\,[m(K,h)-m_+(K)] .
\end{equation}
The right side tends to zero uniformly in $K$. Indeed, $m_+$ is continuous above $K_c$ by Bodineau \cite{Bod}, at $K_c$ by \cite{ADS} and right continuity, and is zero below $K_c$. At positive field use uniqueness and compactness of Gibbs states. Dini's theorem gives the conclusion on each compact interval of couplings. The remaining tail is uniform since the Peierls estimate gives $m_+(K)\to1$ as $K\to\infty$ \cite{FV}.

Set $d=1-s$ and $D(s)=g_{A,K}(s)-g_{A,K}(1)$, suppressing the indices on $D$. For any $\phi<\pi$,
\begin{equation}\label{angular}
 D(s)=o(1)\qquad (d\to0,\ |\arg d|\le\phi)
\end{equation}
uniformly in the family. To prove this, take arbitrary $A_j,K_j$ in the family and $w_j\to0$ with $|\arg w_j|\le\phi/2$. Consider
\[
 v\longmapsto g_{A_j,K_j}(1-|w_j|^2v^2)-g_{A_j,K_j}(1)
 \quad\text{on }\Re v>0 .
\]
By \eqref{moving} the functions are locally bounded, and by \eqref{couple} they tend to zero on the positive real axis. Vitali's theorem gives convergence to zero uniformly on the compact arc containing all $w_j/|w_j|$.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
We give the contour details to keep the uniformity explicit. This is the angular transfer method of Flajolet and Odlyzko \cite{FO}. Take $\pi/2<\phi<\pi$. From a circle about zero deform to the long arc through the negative axis of the circle of radius $|1-\e^{i\phi}|$, the two segments $s=1-r\e^{\pm i\phi}$ for $1/n\le r\le1$, and the small connecting arc $|1-s|=1/n$ through $1-1/n$. The long arc is compact in $\mathcal D$. On the segments $|s|^{-n-1}\le\e^{-cnr}$ for some $c>0$, and on the small arc it is bounded independently of $n\ge2$.

For $D(s)/(1-s)^j$, $j=0,1$, the small arc contributes $o(n^{j-1})$. On the segments put $u=nr$ and use \eqref{angular} with majorant proportional to $\e^{-cu}u^{-j}$ for $u\ge1$. The long arc contributes exponentially little. Thus, writing $S_n=\sum_{k=0}^n c_{A,k}(K)$,
\begin{equation}\label{transfer}
 [s^n]D=o(1/n),\qquad [s^n]\frac{D}{1-s}=S_n-g_{A,K}(1)=o(1).
\end{equation}
Both assertions are uniform. Summation by parts transfers the uniform Cauchy criterion at $s=1$ to the entire interval $0\le s\le1$.

For $h<0$, the change $\sigma_x\mapsto-\sigma_x$ at every site preserves each bond term, replaces $h$ by $|h|$ and multiplies $\sigma_A$ by $(-1)^{|A|}$. Passing from periodic boxes to the unique states at nonzero field gives $G_A(K,h)=(-1)^{|A|}G_A(K,|h|)$. Since $s$ is unchanged, multiplying each partial sum by this same sign preserves its absolute error. As $h\uparrow0$, the limit is $(-1)^{|A|}G_A(K,0)$, the expectation in the spin reversal of the plus state, namely the minus state.
\end{proof}

The same proof with $D(s)=O(|d|^\alpha)$ in the sector, $\alpha>0$, gives $O(n^{-1-\alpha})$ for its coefficients and $O(n^{-\alpha})$ for the endpoint error. We shall also use the proof for differences obtained after subtracting explicit powers of $d$.

\paragraph{Finite-range approximants.}
For sites at graph distance $\ell$, the first toggle in \eqref{toggle} cannot affect the second ratio before order $\ell+1$. Thus the coefficients of $G_{\{i,j\}}-m^2$ vanish through order $\ell$, in agreement with the connected expansion of \cite[\S VII]{LP}. Apply the preceding contour also to $m^2$, which satisfies the same compact and sector bounds and has uniform real limits. Subtracting the degree-$N$ Taylor polynomial of $m^2$ from that of the pair gives the asserted uniform finite-range approximation. The square must itself be truncated to order $N$.
\section{Internal energy and integrated absolute convergence}\label{sec:energy}

Let $p$ be the limit of the logarithm of the partition function per site, and $G=G_{\{0,e_1\}}$. In the notation $P_n=\mathrm{Pal}_n$ of \cite[(1.1)]{LLQS},
\begin{equation}\label{pressure}
 p(K,h)=\log(2\cosh h)+3K-
 \sum_{n\ge1}\frac{(1-y)^nP_n(y)}{n}(s/4)^n .
\end{equation}

\begin{cor}\label{energy}
For $0\le s\le1$ the ordinary sums satisfy
\begin{equation}\label{derivative}
 G(K,h)=1+\frac{4y}{3}\sum_{n\ge1}
 \frac{1}{n}\frac{\dd}{\dd y}\big[(1-y)^n P_n(y)\big](s/4)^n .
\end{equation}
Convergence is uniform in $K\ge0$ and $s\in[0,1]$. At zero field the internal energy per site for coupling $J$ is $-3J G(K,0)$.
\end{cor}

\begin{proof}
At fixed $h>0$ the derivative with respect to the common $K$ of the periodic pressure per site is $3G$ in the same volume, by symmetry and the three undirected bonds per vertex. After removing $3K+h$, the finite-volume pressure coefficients at $z=0$ stabilize as polynomials. Indeed $z\partial_z$ of the remainder is $(1-m)/2$ in the same volume, and the constant term is zero. The same relation identifies the limiting coefficients with those of \eqref{pressure}, either by integration in $z$ near zero or by the positive-field magnetization identity. Coefficientwise differentiation of the stabilized polynomials, with $\dd y/\dd K=-4y$, gives \eqref{derivative} as a Taylor identity. Theorem~\ref{main} gives convergence down to and including zero field. Spin reversal makes both the pressure and the pair correlation even in $h$. Uniform convergence of the derivatives on each compact interval of couplings justifies differentiating the sum there.
\end{proof}

For example, writing $u=s/4$, the first terms are
\[
 1-4y^3u+(-8y^3-20y^5+28y^6)u^2+O(u^3).
\]
At $K=0$ the full result is $1-s$. In the one-dimensional chain, with the same $K,h$ convention, direct diagonalization gives
\[
 G_{\rm chain}=1-\frac{2y}{1-y}
   \left((1-(1-y)s)^{-1/2}-1\right).
\]
The removable value at $y=1$ is $1-s$. At $s=1$ this gives $\tanh K$.

\begin{lem}[Angular interpolation]\label{ang}
Suppose $F(d)$ is holomorphic and bounded for $0<|d|\le r_0<1$, $|\arg d|\le\psi<\pi$ and is $O(d^\beta)$ on the positive real axis, with $\beta>0$. Then on $|\arg d|\le\phi<\psi$ it is $O(|d|^{\beta(1-\phi/\psi)})$. The assertion is uniform for common initial bounds.
\end{lem}
\begin{proof}
In the upper half of the sector put $v=\log d=x+it$ and multiply $F(\e^v)$ by
$\exp(-\beta v-i\beta v^2/(2\psi))$. The modulus of the multiplier is $\exp[-\beta x(1-t/\psi)]$. The product is bounded on both horizontal edges of the half-strip and on its right edge. Insert the additional factor $\exp(-\epsilon\e^{-qv})$ for $0<q\psi<\pi/2$. Apply the maximum principle on finite rectangles, send the left edge to minus infinity and then $\epsilon$ to zero. Reverse the quadratic sign in the lower sector.
\end{proof}

\begin{thm}[Exact integrated error]\label{integrated}
Put $c_n=c_{\{0,e_1\},n}$ and $\beta_n=4^{-n}\binom{2n}{n}$. For $n\ge1$ we have $c_n(K)\le0$ and
\begin{equation}\label{L1}
 \int_0^\infty |c_n(K)|\,\dd K=\frac{\beta_n}{6n},\qquad
 \sum_{n>N}\int_0^\infty |c_n(K)|\,\dd K\sim\frac{1}{3\sqrt{\pi N}}.
\end{equation}
The series on the left in the second assertion is the integrated absolute error of the nearest-neighbour Taylor polynomial at zero field. At any real field its exact analogue has an additional factor $s^n$ in each summand.
\end{thm}
\begin{proof}
We include the sign argument and mixed-derivative identity of Hou \cite{HouR,HouP}, who credits the replica and deletion method of Camia, Jiang and Newman \cite{CJN}. On any finite graph $\mathcal G$ with nonnegative bond couplings $J_e$ and common field $h>0$, set
\[
 P=\frac{Z}{(2\cosh h)^{|V|}\exp(\sum_e J_e)},\quad
 R_D=P_{\mathcal G-D}/P,\quad F_i=\la\sigma_i\ra/w,\quad L_{ab}=1-\la\sigma_a\sigma_b\ra .
\]
Here $\mathcal G-D$ deletes the vertices in $D$. Take two replicas. A site with different spins has signs $(\epsilon_i,-\epsilon_i)$. Between two such sites expand the interaction as $1+(\e^{2J_e\epsilon_i\epsilon_j}-1)$. For $i,a\in D$ define
\[
 V_D(i,a)=2(s/2)^{|D|} R_D^2
 \prod_{e:\, e\cap D\ne\varnothing}\e^{-2J_e}
 \,\E_\epsilon\left[\epsilon_i\epsilon_a
 \sum_{B\subseteq E(D):\,(D,B)\ {\rm connected}}
 \prod_{uv\in B}(\e^{2J_{uv}\epsilon_u\epsilon_v}-1)\right].
\]
The expectation over independent fair signs is nonnegative. Expanding each factor as $\cosh(2J_{uv})-1+\epsilon_u\epsilon_v\sinh(2J_{uv})$ leaves nonnegative weights on all terms surviving the sign average.

The covariance formula for $\partial_{J_{ab}}F_i$ inserts
$(\sigma_i-\sigma_i')(\sigma_a\sigma_b-\sigma_a'\sigma_b')/(2w)$.
Take the component $D$ of the differing site $i$ in the selected bonds. Exactly one of $a,b$ must differ between replicas, and it must be in $D$ by a simultaneous sign flip there. With $a$ that site, the equal-spin insertion at $b$ is $(\sigma_b+\sigma_b')/2$, zero if the spins differ. Across the boundary of $D$, either the exterior spins agree and the interactions cancel, or they differ and only the unselected unit term remains. Thus the complement sums freely over two copies on $\mathcal G-D$. Each site in $D$ contributes $2/(2\cosh h)^2=s/2$ before the sign average. This proves
\[
 \partial_{J_{ab}}F_i=
 \sum_{D\ni i,a,\ b\notin D} V_D(i,a) F_b^{\mathcal G-D}
       + (a\leftrightarrow b),\qquad
 2s\,\partial_s L_{ab}=\sum_i\partial_{J_{ab}}F_i .
\]
The second identity follows by differentiating in $h$. The factors $F_i,R_D$ start at one and $L_{ab}$ at zero. If $F_i,R_D$ have nonnegative coefficients through order $n-1$ on every graph, the factor $s^{|D|}$ gives nonnegativity at order $n$ for $\partial_{J_{ab}}F_i$ and hence $L_{ab}$. Integration from zero couplings gives the claim for $F_i$. Successive edge deletions give it for $R_D$, using $P_{\mathcal G\setminus e}/P_{\mathcal G}=1+(\e^{2J_e}-1)L_e/2$ and the fact that isolated vertices have normalized partition function one. This completes the induction. An absent edge may be marked with coupling zero. Stabilization transfers the sign to the lattice.

Now write $A_n(K)=[s^n](m(K,h)/w)$. The mixed derivative identity on transitive cubic tori, or \eqref{pressure}--\eqref{derivative}, gives
\begin{equation}\label{density}
 A_n'(K)=-6n c_n(K),\qquad A_n(0)=0,\qquad A_n(\infty)=\beta_n
 \quad(n\ge1).
\end{equation}
Indeed, $\partial_Km=3\partial_hG$ and $\partial_hs=-2sw$. At $K=0$ the spins are independent. At $y=0$ only the two constant configurations survive on a connected torus, so $m=1+O(z^{|V|})$ and $1/w=(1-s)^{-1/2}$ gives the stated endpoint for $|V|>n$. Integration proves the first formula in \eqref{L1}. The tail follows by Stirling's formula, and the error identity follows from the common sign and Tonelli's theorem.
\end{proof}

\section{Two-point functions from individual moments}\label{sec:ratio}

Fix distinct $i,j$. For $h>0$ define $a_n,b_n$ by
\[
 A(s)=\frac{G_{\{i,j\}}(K,h)}{w m(K,h)}=\sum_{n\ge0}a_ns^n,\qquad
 B(s)=\frac{1}{w m(K,h)}=\sum_{n\ge0}b_ns^n .
\]
The coefficients can be found by finite division at constant term one. Both sequences are moments of probability measures on $[0,1]$. In fact $G_{\{i,j\}}/m$ is a consecutive-product ratio, and $1/m$ is the reciprocal of one. In $|z|<1$ each has positive real part, real coefficients and value one at zero. These finite-volume properties persist by the compact bounds for the ratios and their reciprocals. Pairing conjugate points in the Herglotz integral gives the kernel
\[
 \frac{1-z^2}{1-2z\cos t+z^2}=\frac{w}{1-s\cos^2(t/2)} .
\]
Dividing by $w$ proves the moment assertion. In particular $b_n$ is nonnegative and nonincreasing.

\begin{thm}\label{onecoeff}
For $n\ge1$, $b_n>0$ and
\[
 \lim_{n\to\infty}\ \sup_{K\ge0,\ i\ne j}
  \left|\frac{a_n}{b_n}-G_{\{i,j\}}(K,0)\right|=0 .
\]
If $D(s)=O(|1-s|^\alpha)$ in a sector as in Section~\ref{sec:transfer} for a subfamily of pairs, their ratio error is $O(n^{-\alpha})$ with the same uniformity.
\end{thm}

\begin{proof}
Let $s_n=1-1/(2n)$ and $t_n=1-1/(32n)$. Since $m$ increases with real field, $B(t_n)\ge4B(s_n)$. Bernoulli's inequality gives $s_n^j\ge1/2$ for $j<n$. Thus
\[
 4B(s_n)\le B(t_n)\le 2B(s_n)+32n b_n,\qquad
 0<B(s_n)\le16n b_n .
\]
For $|\arg(1-s)|\le\phi<\pi$, the moment representation gives
\[
 |B(s)|\le\sec(\phi/2)\,B(1-|1-s|),
\]
where for negative real arguments $B$ denotes its integral continuation. Indeed
$|1-ts|\ge\cos(\phi/2)(1-t+t|1-s|)$ for $0\le t\le1$. For $n\ge2$ on the whole contour of Section~\ref{sec:transfer}, $|1-s|\ge1/n$, so $|B(s)|\le\sec(\phi/2)B(s_n)$. Taking the coefficient of $D(s)B(s)$ by the same contour gives
\[
 |a_n-G_{\{i,j\}}(K,0)b_n|=o(B(s_n)/n).
\]
The lower bound on $b_n$ proves the result. A power in the sector gives $O(B(s_n)n^{-1-\alpha})$ in the last display.
\end{proof}

The use of individual moments for magnetization is present in \cite[Corollary 7.2]{LLQS}. For rooted zero measures at a single site on finite graphs see also Watanabe \cite[Lemma 12.9 and (12.6)]{Wat}. Classical ratio Tauberian results, for example \cite[\S 2.10]{BGT}, also address passage from transforms to cumulative quantities. Here the contour gives a single-index estimate uniform in both the spin separation and the temperature, including cases where $m_+=0$.
\section{Rates and coefficient asymptotics}\label{rates}

\subsection{Away from the critical coupling}
For analyticity in the field near zero at $K<K_c$ and fixed support see Ott \cite[Theorem 1.5]{Ott}. Here we need uniformity over the spin locations. Write $\alpha_K$ for the limiting modulus of the first Lee--Yang zero in the field $h$ on free boxes. By Jiang and Newman \cite[Theorem 1 and Corollary 1]{JN}, it is the radius of analyticity of the pressure at zero and is positive for $K<K_c$. For the corresponding local response on general graphs see Hou \cite{HouZ}.

\begin{thm}\label{away}
For fixed $K\ne K_c$ and a fixed integer $a\ge1$, uniformly over $|A|\le a$,
\begin{equation}\label{offcrit}
 c_{A,n}(K)=-\frac{\partial_h G_A(K,0+)}{2\sqrt\pi}\,n^{-3/2}
                  +O_{K,a}(n^{-5/2}).
\end{equation}
For $K>K_c$ the leading coefficient in \eqref{offcrit} is strictly negative for every pair of distinct sites. For $0\le K<K_c$ and $a\ge2$,
\[
 \lim_{n\to\infty}
 \left(\sup_{\substack{|A|\le a\\ |A|\ {\rm even}}}|c_{A,n}(K)|\right)^{1/n}
 =\cos^2\alpha_K .
\]
This is a rate for the supremum. The sites may depend on $n$.
\end{thm}
\begin{proof}
Truncated two-point functions in the zero-field plus state are bounded by $C\e^{-c\|x-y\|_1}$ for fixed $K\ne K_c$ \cite{DCT,DGR}. Tilt this infinite-volume state by $\exp(h\sum_{x\in V}\sigma_x)$ for finite $V$. By the inhomogeneous GHS inequality \cite{GHS,Lebowitz} the bound persists for every $h\ge0$. For a repeated site this follows directly from $\operatorname{Var}(\sigma_i)=1-\la\sigma_i\ra^2$. This follows first by comparing the two fields in finite plus boxes and then taking the limit with $V$ fixed.

We give details justifying the differentiation used below. In each tilted state,
\[
 |\cov(\sigma_U,\sigma_W)|\le
 \sum_{i\in U,\ j\in W}\cov(\sigma_i,\sigma_j).
\]
Indeed $\sum_{i\in U}\sigma_i\pm\sigma_U$ are both increasing. Use positive association for the corresponding functions on $U,W$ and add the two inequalities with matching or opposite signs. This proof includes overlapping sets.

For $k\ge1$ the $k$th derivative of the tilted expectation of $\sigma_A$ is the sum over $x_1,\ldots,x_k\in V$ of the joint cumulant of $\sigma_A,\sigma_{x_1},\ldots,\sigma_{x_k}$. We may take $A\ne\varnothing$. Put $R=\max_j\operatorname{dist}(x_j,A)$. Regard $A$ as one block and each of the $k$ sites as another. For $R>0$ join blocks at distance less than $R/(2k)$. The block containing a farthest site cannot be reached from $A$ in at most $k$ steps. Separate the component of $A$ from its complement. In the moment formula for the cumulant replace each moment crossing the separation by the product of its two within-group moments. The resulting cumulant vanishes by independence under the product of the two marginal laws. Each replaced moment changes by at most $C_{K,a,k}\e^{-cR/(2k)}$ by the covariance bound, since repeated spins cancel. The number of terms depends only on $k$ and all moments have modulus at most one. This bounds the original cumulant by the same exponential up to a constant. For $R=0$ a constant suffices.

There are at most $(C a(1+R)^3)^k$ tuples within distance $R$ of $A$. Thus every fixed derivative order is bounded uniformly in $V$, in $h\ge0$ and in the locations. At $h=0$ the state is unchanged. For $h>0$, any subsequential limit as $V\uparrow\Z^3$ satisfies the homogeneous Gibbs equations, since each fixed finite neighbourhood eventually lies in $V$. Uniqueness identifies the limit. Extend the summand by zero outside $V^k$. For each fixed $A$, dominated convergence in the tuple sum gives the limits of all derivatives at every $h\ge0$. The next derivative bound gives equicontinuity, hence continuity of these limits. Passing to the limit in the integrated derivative identities on compact field intervals identifies them with derivatives, from the right at zero. Taylor's formula now has a remainder uniform in the locations. No uniformity in $K$ near $K_c$ is claimed.

Substitute $h=\atanh\sqrt d$ and subtract the resulting polynomial in $\sqrt d$ through degree six. The remainder is $O(d^{7/2})$ on the real axis and bounded in each closed subsector. In Lemma~\ref{ang} take $\psi=23\pi/24$ and $\phi=25\pi/48$. The power on the smaller sector is $147/92>3/2$. Section~\ref{sec:transfer} now applies. Since
\[
 [s^n]\sqrt{1-s}=-\frac{1}{2\sqrt\pi}\,n^{-3/2}+O(n^{-5/2}),
\]
and the higher odd powers contribute $O(n^{-5/2})$, this proves \eqref{offcrit}. For $K>K_c$ the term $x=i$ alone in the derivative of a pair $\{i,j\}$ contributes $m_+(K)(1-G_{\{i,j\}}(K,0))>0$ by finite energy, and all other terms are nonnegative by Griffiths' inequalities.

\emph{The sharp rate below $K_c$.}
At $K=0$, $\alpha_0=\pi/2$ and $g_{A,0}=(1-s)^{|A|/2}$. Assume $0<K<K_c$ and put $\rho=\cos^2\alpha_K$. Then $0<\alpha_K<\pi/2$ by \cite{JN} (see also the correction to the Ursell monotonicity argument in \cite{CJN}) and the two-site partition function, whose first imaginary zero satisfies $\cos(2\alpha)=-\e^{-2K}$. In a free box containing $A$, put $\epsilon=|A|\bmod 2$. The quotient
\[
 Q_A(s)=g_{A,K}^{\rm free}(s)/w^\epsilon
\]
is rational in $s$. Indeed it is rational in $w$ by \eqref{coordinates} and even by spin reversal, with a removable singularity at $w=0$ when $\epsilon=1$. The points $w=\pm1$ are regular by the two constant configurations. Every finite pole therefore comes from a field zero $h=i\theta$, with representative $|\theta|<\pi/2$, and lies at $s=\sec^2\theta\ge1/\rho$ by \cite{JN}.

Take $1<R<r<1/\rho$. On $|s|=r$, except at $s=r$, choose $\Re w>0$. Each insertion ratio in Section~2 has modulus at most
\[
 \frac{1+|z|}{1-|z|}=\frac{(|1+w|+|1-w|)^2}{4\Re w}
 \le C_r |s-r|^{-1}.
\]
Indeed $2\Re w\,|\Im w|=|\Im s|$, which is comparable to $|s-r|$ near $r$ on the circle. Elsewhere $\Re w$ is bounded below. Also $|w|\ge\sqrt{r-1}$. Thus $(s-r)^aQ_A(s)$ is uniformly bounded on the circle, including $r$ by continuity, and hence inside by the maximum principle. Dividing on $|s|=R$ and using Cauchy's estimate gives $O_{R,r,a}(R^{-n})$ for the coefficients of $Q_A$. This passes to the lattice by fixed-order locality, since the free boundary eventually lies outside all neighbourhoods used in Section~2. Letting $R$ increase to $1/\rho$ proves the upper bound.

For sharpness let $\mathcal M(s)=m(K,h)/w=\sum A_ns^n$. Its radius is exactly $1/\rho$. A larger radius would make $\tanh h\,\mathcal M(\sech^2 h)$ analytic in a disk of radius strictly between $\alpha_K$ and $\pi/2$ about zero, since
$|\cosh h|^2=\sinh^2(\Re h)+\cos^2(\Im h)$.
On the positive real axis this function is the field derivative of the pressure. Integration would extend the pressure to that disk, contradicting \cite{JN}. The Herglotz argument in Section~5 applied to $m$ gives $A_n=\int x^n\,\dd\nu(x)$ for a probability measure on $[0,1]$. Thus $\sup\operatorname{supp}\nu=\rho$, $A_n^{1/n}\to\rho$ and $A_k\le\rho A_{k-1}$ for $k\ge1$.

Write $L_n=[s^n]\mathcal M^2$, the diagonal convolution in \cite{HouR}. By symmetry,
\[
 nL_n=2\sum_{k=1}^n k A_k A_{n-k}\le(n+1)\rho L_{n-1}.
\]
For a pair at distance at least $n$, Section~3 gives $c_{A,n}=[s^n](1-s)\mathcal M^2=L_n-L_{n-1}$. For all sufficiently large $n$, $1-(1+1/n)\rho>0$ and $L_{n-1}\ge A_{n-1}$, so its modulus is at least $(1-(1+1/n)\rho)A_{n-1}$, proving the matching lower bound.
\end{proof}

\subsection{Where the integrated error lies}

For the nearest-neighbour correlation $G=G_{\{0,e_1\}}$, the normalized error at a single order has a limiting distribution in the coupling. Its left endpoint is the critical coupling.

\begin{cor}\label{tv}
For $n\ge1$ put $f_n(K)=6n|c_n(K)|/\beta_n$. These probability densities converge in $L^1(0,\infty)$ to
\[
 f(K)=3\partial_h G(K,0+)\quad(K\ne K_c).
\]
The limiting law is $\dd m_+$, with support $[K_c,\infty)$. In particular the coefficient ratios $A_n/\beta_n$ converge uniformly to $m_+$ and their derivatives converge in $L^1$. The normalized integrated error of the entire zero-field tail has the same limit in total variation.
\end{cor}
\begin{proof}
Equation \eqref{density} identifies $A_n/\beta_n$ as the distribution function of $f_n$. By Theorem~\ref{away} and $\beta_n\sim(\pi n)^{-1/2}$ we have $f_n\to f$ pointwise off $K_c$. We verify the mass of $f$ without interchanging an infinite-volume limit with a coupling derivative.

Fix $K\ne K_c$ and a finite box $V$ about the origin. Write $E_V$ for all edges meeting $V$, $B_V=\sum_{ij\in E_V}\sigma_i\sigma_j$ and $S_V=\sum_{i\in V}\sigma_i$. For $\delta>0$, bound $m_+(K+\delta)$ from below by the magnetization at the origin in the plus state at $K$ tilted by $\exp(\delta B_V)$. This is Griffiths' comparison. For an upper bound take the same change of couplings and add field $6\delta$ outside $V$. At a fixed neighbour configuration the added field dominates the missing change in the local field at each exterior site. The single-site comparison for attractive systems gives the upper bound. Both comparisons hold first in plus boxes, then in the limit. The upper state is the homogeneous state at $(K,6\delta)$ tilted by $\exp(\delta(B_V-6S_V))$.

Differentiate the two bounds from the right at zero. The tilts are finite, so the first-order terms from the tilts use only convergence of local moments. With covariances in the zero-field plus state at $K$, the resulting lower and upper bounds on the lower and upper right difference quotients are respectively
\[
 \cov(\sigma_0,B_V),\qquad
 \cov(\sigma_0,B_V)+6\sum_{x\notin V}\cov(\sigma_0,\sigma_x).
\]
Here the homogeneous field derivative was computed in the proof of Theorem~\ref{away}. The last sum tends to zero by exponential decay. The bond sum converges absolutely by the covariance bound there. Translating each bond to the origin and summing over the three orientations gives
\[
 \partial_{K+}m_+(K)=\sum_{\{i,j\}}\cov(\sigma_0,\sigma_i\sigma_j)
 =3\sum_x\cov(\sigma_x,\sigma_0\sigma_{e_1})=f(K).
\]
For completeness, this finite right derivative suffices for absolute continuity. On a compact interval away from $K_c$, cover the interval by the countably many sets on which all forward slopes at distances less than $1/j$ are at most $j$, for $j=1,2,\ldots$. Restricted to each such set the monotone function $m_+$ is $j$-Lipschitz, using its range $[0,1]$ for larger distances. It therefore maps null sets to null sets. Continuity and monotonicity now give absolute continuity by the Banach--Zarecki theorem. Alternatively, off-critical analyticity follows from D'Alimonte and Gassmann \cite[Corollary 1.5]{DG}.

There is no atom at $K_c$ by continuity, and $m_+(0)=0$, $m_+(\infty)=1$ by the low-temperature contour bound \cite{FV}. Thus $\int f=1$. The support follows from the two phases and the strict derivative bound in Theorem~\ref{away}. Dominated convergence for $\min(f_n,f)\le f$ gives $\int |f_n-f|\to0$, hence the distribution functions converge uniformly. Finally, the normalized tail density is a convex combination of the $f_n$ for $n>N$, by the common sign in Theorem~\ref{integrated}.
\end{proof}

This strengthens convergence of the magnetization moments in \cite[Corollary 7.2]{LLQS} in the coupling variable. The mass spreads over the ordered phase. Locating the onset of the support from finitely many densities would require further estimates.

A finite example illustrates the distinction between convergence and localization of the edge. Take $K_0=\atanh(1/5)$, so $y_0=4/9$. In a plus box identify the boundary with a single vertex. The magnetization at the origin equals its zero-field correlation with that vertex. Removing a simple path between the sources leaves an even subgraph, bounded after summation by the denominator. At distance $r$ from the boundary this gives the upper bound $\sum_{j\ge r}6\cdot5^{j-1}(\tanh K)^j$, tending to zero for $K<K_0$. Thus $K_0\le K_c$ and $m_+(K_0)=0$ by continuity. In contrast, using the \href{https://github.com/DavetheSlayer/3d-ising-formalization-evidence/blob/3c6e9293e33e4cb5f704ebbdc4cbae9515d0adb4/data/b_nk_n1_to_34.csv}{archived order-34 row} of \cite{LLQS} in \eqref{pressure} gives
\[
  \int_0^{K_0} f_{34}(K)\,\dd K
 =\frac{2(5/9)^{34}P_{34}(4/9)}{\binom{68}{34}}
 \in(0.60901,0.60902).
\]
The interval follows by rational substitution. At order 34 the total variation distance from the limiting law therefore still exceeds $0.609$.

\subsection{Field bounds and even products}

For the rate corollary below we use the following real-field estimate for some $\rho>0$. Neither Lemma~\ref{even} nor Theorem~\ref{abs} needs this estimate.
\begin{equation}\label{field}
 m(K_c,h)\le C h^\rho,\qquad 0<h\le1/2.
\end{equation}
No matching lower bound or existence of a critical exponent is required.

\begin{lem}\label{even}
For even $|A|$ and $h>0$,
\begin{equation}\label{pairest}
 0\le G_A(K,h)-G_A(K,0)
 \le \sum_{\{i,j\}\subset A}\big(G_{\{i,j\}}(K,h)-G_{\{i,j\}}(K,0)\big)
 \le \binom{|A|}{2}\big(m(K,h)^2-m_+(K)^2\big).
\end{equation}
\end{lem}
\begin{proof}
Compare two strictly positive fields on a torus using the random-cluster representation with a ghost vertex. Each spin is joined to the ghost by a bond of coupling equal to the field. The Edwards--Sokal coupling and stochastic monotonicity \cite{Grimmett} give a coupling in which raising the field coarsens the partition into clusters. The product expectation is the probability that every cluster other than the ghost cluster meets $A$ evenly. As $|A|$ is even, this is equivalent to even intersection for all clusters. It is an increasing event. If it changes, some pair of marked sites changes from disconnected to connected. A union bound gives the middle inequality because pair expectations are connection probabilities. The truncated pair correlation is nonincreasing with field by GHS. This gives the last bound. Pass to infinite volume first, then let the smaller field decrease to zero.
\end{proof}

\subsection{Absolute summation with a sharp dependence on the field}\label{sec:abs}

The result below controls a sum of absolute values even when the coefficients have both signs. For example, at $K=0$ a four-spin product equals $(1-s)^2$. Write
\[
 \|f\|_1=\sum_{n\ge0}|f_n|,\qquad
 D_t(f)=\sum_{n\ge1}|f_n|(1-t^n),\qquad f(s)=\sum_{n\ge0}f_n s^n .
\]
Thus $D_t(f)=(1-t)\sum_{j\ge0}t^j\sum_{n>j}|f_n|$ for $0\le t<1$. For $t=\sech^2 h$, $h>0$, set
$\Delta_r=m(K,h)^r-m_+(K)^r$, $r=1,2$.

\begin{thm}[Absolute tails of spin products]\label{abs}
For each $a\ge2$ there is an effective constant $C_a$ such that $\|g_{A,K}\|_1\le C_a$ when $|A|\le a$. For all $K\ge0$ and $0<h<\infty$,
\begin{align}
 \Delta_1&\le \sup_{\substack{|A|\le a\\ |A|\ {\rm odd}}}D_t(g_{A,K})
                \le C_a\Delta_1,\label{oddweight}\\
 \Delta_2&\le \sup_{\substack{|A|\le a\\ |A|\ {\rm even}}}D_t(g_{A,K})
                \le C_a\Delta_2.\label{evenweight}
\end{align}
Consequently for $N\ge1$, $h_N=\operatorname{arsinh}(N^{-1/2})$ and $r=1$ for odd products, $r=2$ for even products,
\begin{equation}\label{abstail}
 \sum_{n>N}|c_{A,n}(K)|
 \le\frac{C_a}{1-\e^{-1}}\left[m(K,h_N)^r-m_+(K)^r\right].
\end{equation}
In particular the absolute tails tend to zero uniformly in $K\ge0$ and the locations of the spins.
\end{thm}

\begin{proof}
\emph{The signs needed for multiple insertions.}
Take independent replicas on a finite ferromagnetic graph with common field. Use the duplicate variables of Percus and Lebowitz \cite{Percus,Lebowitz},
\[
 d_j=(\sigma_j-\sigma'_j)/2,\qquad u_j=(\sigma_j+\sigma'_j)/2.
\]
Write $F\succeq0$ for nonnegative Taylor coefficients in $s$. Define $W_B$ for each even set $B$ and $H_{B,i}$ whenever $i\notin B$ by
\[
 W_B=\E\prod_{j\in B}d_j,\qquad H_{B,i}=\E\,u_i\prod_{j\in B}d_j,\qquad W_\varnothing=1.
\]
We claim, for any two choices $(B,i),(C,j)$,
\begin{equation}\label{signs}
 W_B\succeq0,\qquad W_B-H_{B,i}\succeq0,\qquad
 W_BW_C-H_{B,i}H_{C,j}\succeq0 .
\end{equation}

Use Hou's component expansion \cite{HouC} in the normalization of Section~\ref{sec:energy}. Collect the union $U$ of all selected disagreement components meeting $B$, including isolated marked sites. For $B=\varnothing$ take $U=\varnothing$. The common weight is
\[
 p_B(U)=(s/2)^{|U|}R_U^2
 \prod_{e:\,e\cap U\ne\varnothing}\e^{-2J_e}
 \,\E_\epsilon\left[
 \prod_{b\in B}\epsilon_b
 \sum_{F\subseteq E(U)}^{*}\ \prod_{kl\in F}
  (\e^{2J_{kl}\epsilon_k\epsilon_l}-1)\right],
 \qquad U\supseteq B.
\]
The star requires every component of $(U,F)$ to meet $B$. Unselected edges contribute one in the expansion, including those between different selected components. On edges leaving $U$ either the exterior signs agree between replicas or the edge is unselected, so the two exterior copies sum freely on the deletion graph. The sign average is nonnegative by the same expansion into even and odd edge terms used for $V_D$ in Section~\ref{sec:energy}. The normalization can also be checked directly. The factor preceding the sign average equals $2^{|U|}(Z_{\mathcal G-U}/Z_{\mathcal G})^2$ for the unnormalized partition functions, cancelling the denominator of the fair-sign average. Thus $p_B(U)\succeq0$ by the deletion-ratio sign of Hou \cite{HouP}. We obtain
\[
 W_B=\sum_{U\supseteq B}p_B(U),\qquad
 H_{B,i}=\sum_{U\supseteq B}p_B(U)\,m_i^{\mathcal G-U},
\]
where the factor is set to zero when $i\in U$.

On every deletion graph the sitewise sign $1-m_i\succeq0$ follows from
\[
 \partial_s(1-m_i)=\frac{\sum_x\cov(\sigma_i,\sigma_x)}{2s\sqrt{1-s}} .
\]
Indeed each covariance has nonnegative coefficients and zero constant term by Hou \cite{HouP,HouR}. In the notation of Section~\ref{sec:energy} it is the sum of $V_D(i,x)$ over $D\supseteq\{i,x\}$, by inserting $2d_id_x$. The formula includes $x=i$, with $\epsilon_i^2=1$. Since $1-m_i$ vanishes at $s=0$, integration gives the second sign. For the third, expand the product of the two sums. If both sites survive, $m_i^{\mathcal G-U}m_j^{\mathcal G-U'}$ is a full pair expectation on the \emph{disjoint union} of the two deletion graphs at the same field. One minus this pair has nonnegative coefficients by the pair sign in Section~\ref{sec:energy}. If a site is deleted the multiplier of $p_B(U)p_C(U')$ in the difference is one. This proves \eqref{signs}, even if $i=j$ in the original graph.

\emph{Taking the limit.}
For a nonempty marked set $A$, let $P_A=W_A$ if $|A|$ is even and $P_A=H_{A\setminus\{i\},i}$ with a chosen $i\in A$ otherwise. Expanding in the two replicas gives
\begin{equation}\label{triang}
 P_A=2^{-|A|}\sum_{J\subseteq A}
       (-1)^{|J\cap B|}g_{J,K}\,g_{A\setminus J,K},
\end{equation}
where $B$ is the set of difference insertions and $g_{\varnothing,K}=1$. For each fixed order choose a periodic cube large enough to embed the neighbourhoods used in Section~2 for every subset of the marked sites in both observables. Equation~\eqref{triang} then identifies the replica coefficients through that order with their lattice values. Thus \eqref{signs} passes to the lattice without requiring a limit for any individual deletion graph. The common field on the torus matters here. Frozen exterior spins would add boundary fields to the derivative identities. At real positive fields $0\le H_{B,i}\le W_B\le1$ by the component formula and the definition of $W_B$. The same bounds hold at the endpoint by continuity from the right in field. For a series with nonnegative coefficients its value there equals its coefficient sum by monotone convergence. In particular
\[
 \|W_B\|_1\le1,\qquad \|H_{B,i}\|_1\le2,\qquad
 \|H_{B,i}H_{C,j}\|_1\le2 .
\]

\emph{Weighted absolute variation.}
For a product of $b$ spins on any fixed finite number of independent copies, the real change from zero to field $h$ is bounded by $b\Delta_1$ by \eqref{couple}. For even $b$ it is also bounded by $\binom b2\Delta_2$, by the proof of Lemma~\ref{even} on a disjoint union. With the ghost spin fixed at $+1$, the copies are independent, so pairs in different copies have expectation $m^2$. The positive-field limits select independent plus states as $h\downarrow0$. To retain a coupled partition at the endpoint, restrict to the marks and the ghost and take a subsequential limit of the two-field law on this finite space, first in volume and then as the smaller field decreases to zero. These bounds apply to linear combinations with sum of absolute multipliers at most one, in particular to \eqref{triang} and products of such formulas, with the total number of insertions.

For $f\succeq0$, $D_t(f)=f(1)-f(t)$. Thus $D_t(W_B)\le\binom{|B|}2\Delta_2$. Writing $H=W-(W-H)$ and using \eqref{signs} gives $D_t(H)\le3b\Delta_1$ for $b$ insertions. Likewise
\[
 D_t(H_{B,i}H_{C,j})\le 3\binom b2\Delta_2,
 \qquad b=|B|+|C|+2 ,
\]
by subtracting the last difference in \eqref{signs} from $W_BW_C$.

In \eqref{triang} the two terms containing $g_{A,K}$ give $2^{1-|A|}g_{A,K}$. Solving recursively expresses each $g_{A,K}$ as a polynomial in $W$ and $H$ whose monomials have total insertion count $|A|$. The sum of absolute coefficients is at most $b_{|A|}$, where $b_1=1$ and
\[
 b_k=2^{k-1}+\tfrac12\sum_{j=1}^{k-1}\binom kj b_j b_{k-j}\qquad(k\ge2).
\]
In each monomial, group the $H$ factors in pairs, leaving one unpaired precisely for odd $|A|$. The inequalities
\[
 \|fg\|_1\le\|f\|_1\|g\|_1,\qquad
 D_t(fg)\le\|f\|_1D_t(g)+\|g\|_1D_t(f)
\]
follow from convolution and $1-t^{i+j}\le(1-t^i)+(1-t^j)$. There are at most $a$ grouped factors. Each has norm at most two and weighted sum at most $6a^2\Delta_r$, since $\Delta_2\le2\Delta_1$ and an unpaired factor occurs only for $r=1$. Thus $C_a=6a^3 2^a\max_{1\le k\le a}b_k$ suffices, including the empty product.

For the odd lower bound take one spin. For the even lower bound send the two sites of a pair infinitely far apart. At each field the pair tends to the square of the magnetization by clustering in the extremal state. Equivalently, use the spatial ergodic theorem on the two fields and average the pairs. The inequality $D_t(f)\ge|f(t)-f(1)|$ gives both lower bounds. Finally $\sech^2 h_N=N/(N+1)$, so $1-t^n\ge1-\e^{-1}$ for $n>N$ at this value of $t$. Apply the uniform real-field convergence proved in Section~\ref{sec:transfer}.
\end{proof}

The sharpness in \eqref{oddweight}--\eqref{evenweight} concerns weighted sums. For one and two spins the unweighted tails also admit exact comparisons. Write $T_N(A)=\sum_{n>N}|c_{A,n}|$. For all $K\ge0$,
\[
 T_N(\{0\})=\sum_{j=0}^N\beta_{N-j}A_j-m_+,\qquad
 \sup_{i\ne j}T_N(\{i,j\})=L_N-m_+^2,\qquad L_N=\sum_{j=0}^N A_j A_{N-j}.
\]
Indeed, $1-m$ and $1-m^2$ have nonnegative coefficients by \eqref{signs} with empty difference sets. Their corresponding partial sums for $m$ and $m^2$ are $[s^N]m/(1-s)$ and $[s^N]m^2/(1-s)$. Hou's pair and covariance signs \cite{HouP,HouR} give $0\le-c_{\{i,j\},n}\le-[s^n]m^2$ for $n\ge1$. For distance greater than $N$ the partial sum of the pair is $L_N$ by Section~3. Clustering gives equality in the supremum as a limit.

For a singleton the optimal comparison at each $N\ge1$ is
\[
 T_N(\{0\})\ge q_N\big(m(K,h_N)-m_+(K)\big),\qquad q_N=\beta_N\sqrt{N+1}\downarrow 1/\sqrt\pi.
\]
Indeed, put $d_j=A_j/\beta_j-m_+\downarrow0$ by \cite{HouI,HouR}, $t=N/(N+1)$ and $V=\sum_{j<N}\beta_j(d_j-d_N)$. Since $\sum_{j=0}^N\beta_j\beta_{N-j}=1$ and $\beta_{N-j}\ge\beta_N$,
\[
 T_N(\{0\})\ge d_N+\beta_N V,\qquad
 m(K,h_N)-m_+=d_N+\sqrt{1-t}\sum_{j\ge0}\beta_j t^j(d_j-d_N)
 \le d_N+V/\sqrt{N+1}.
\]
Now $q_0=1$, the successive ratios are below one by the binomial formula, and the limit follows from Stirling's formula. Equality holds at $K=0$, since $m=\sqrt{1-s}$ and $T_N(\{0\})=\beta_N$.
For pairs a universal lower bound by a positive multiple of $\Delta_2$ at $h_N$ would fail at $K=0$, since the series terminates. At $K_c$ the pair supremum is $L_N\ge (A_N/\beta_N)^2$ by the same monotonicity. Under the additional scale hypotheses of \cite{HouB}, $A_N/\beta_N\asymp m(K_c,h_N)$ there. This last comparison is unnecessary for Theorem~\ref{abs}.

\subsection{Taking the supremum before summation}
The next estimate reverses the order of the sum and the supremum at and below $K_c$. It uses \eqref{field} in addition to the assumptions of Theorem~\ref{abs}.

\begin{cor}\label{ratescor}
Under \eqref{field} with $0<\rho<1$, for every $0<\alpha<\rho$,
\begin{align}
 \sum_{n>N}\sup_{\substack{0\le K\le K_c,\ |A|\le a\\ |A|\ {\rm even}}}|c_{A,n}(K)|
       &=O_{a,\alpha}(N^{-\alpha}),\label{tail}\\
 \sum_{n>N}\sup_{\substack{0\le K\le K_c,\ |A|\le a\\ |A|\ {\rm odd}}}|c_{A,n}(K)|
       &=O_a(N^{-\rho/2}).\nonumber
\end{align}
The ratio error in Theorem~\ref{onecoeff} is $O_\alpha(n^{-\alpha})$ on the same coupling interval.
\end{cor}
\begin{proof}
For odd products use \eqref{moving} and \eqref{couple}, together with $m(K,h)\le m(K_c,h)$ and $m_+=0$ on this interval. This gives $O(|1-s|^{\rho/2})$ throughout each closed subsector near one, so the contour gives $O(n^{-1-\rho/2})$ for each coefficient.

For even products put $d=1-s$ and $t=1-|d|$. When $|s|\le1$ and $0<|d|\le\tanh^2(1/2)$, we have
\[
 |1-s^j|\le\min(2,j|d|)\le \frac{2(1-t^j)}{1-\e^{-1}} .
\]
Thus \eqref{evenweight} and \eqref{field} give $|g_{A,K}(s)-g_{A,K}(1)|=O_a(|d|^\rho)$ there. This includes every ray $|\arg d|\le\theta<\pi/2$ sufficiently near zero. Between the angles $\theta$ and $\psi=3\pi/4$ use the proof of Lemma~\ref{ang} after rotation by $-\theta$, and reflect below the axis. The exponent at angle $\phi\in(\pi/2,\psi)$ is $\rho(\psi-\phi)/(\psi-\theta)$. Taking $\theta$ and $\phi$ sufficiently close to $\pi/2$ on the two sides makes it larger than $\alpha$. The contour now gives the first assertion and the ratio estimate.
\end{proof}

\paragraph{Recent inputs.}
Pei \cite[Theorem 1.2 and Corollary 1.3]{Pei} gives \eqref{field} for any $\rho<1/176257$ in dimension three. A stronger estimate follows from a different recent preprint. Write $G(x)=G_{\{0,x\}}(K_c,0)$ for $x\ne0$, $G(0)=1$, $g(r)=G(re_1)$ and $B_r=\sum_{\|x\|_\infty\le r}G(x)^2$. Li, Mei and Xia \cite[Proposition 3.5, (3.8)]{LMX}, with their parameter $\lambda=1$, give
\begin{equation}\label{LMX}
 m(K_c,h)\le C\big((hB_r)^{1/3}+\sqrt{g(r+1)}\big).
\end{equation}
For example the usual pointwise bound \cite[(1.6)]{DP} $G(x)\le C/(1+\|x\|_\infty)$ gives $B_r=O(r)$. Taking $r=\lceil h^{-2/5}\rceil$ gives $\rho=1/5$.

There is a strict improvement if one also uses the relative bubble bound of Wang \cite[Theorem A]{Wang} or the alternative proof in \cite[Theorem 1.1 and Corollary 1.2]{Hub}. For some $0<\delta<1$ it gives $B_r=O(r^{1-\delta})$ and $g(r)=O(r^{-1-\delta/2})$. With $r=\lceil h^{-4/(10-\delta)}\rceil$ in \eqref{LMX}, both terms have the same order bound, so one can take
\[
 \rho=\frac{2+\delta}{10-\delta}>\frac15 .
\]
Thus these preprint estimates together give \eqref{tail} for even products with some $\alpha>1/5$ and the odd-product bound with an exponent above $1/10$. The power saving $\delta$ is unspecified. These recent inputs are used only for the quantitative critical corollary. In particular \eqref{L1} and the uniform ordinary summation theorem do not depend on them.

\section{An explicit finite error estimate}\label{certificate}

For even $|A|\le a$, a box $\Lambda$ containing $A$ and $0<R<1$, put
\[
 H=\atanh\sqrt R,\qquad
 \Delta=G^+_{A,\Lambda}(K,H)-G^{\rm free}_{A,\Lambda}(K,0),\qquad M=8^a+1 .
\]
Both terms in $\Delta$ are finite spin sums. The bound below is intended to give an explicit certificate for the Taylor remainder. Direct box enclosures can be considerably sharper for the value of the observable.

\begin{prop}\label{finite}
If $NR\ge400$, then
\[
 |S_N-G_A(K,0)|\le
 10 M^{9/10}\Delta^{1/10}+2M\e^{-NR/1600}+M\,3^{-N/2}.
\]
For fixed $K,A$, the right side tends to zero if $R=N^{-1/2}$ and the boxes increase to the lattice.
\end{prop}
\begin{proof}
Griffiths' inequalities give $0\le D(1-d)\le\Delta$ for $0\le d\le R$. One can add the missing interactions to a free box for the lower bound and impose plus spins on its external boundary by positive fields for the upper bound. The free state has the same even products as the plus state \cite{Rao}. For the upper term bound $H$ first by a fixed positive field, pass to infinite volume and then let this field decrease to zero. This proves the asserted limit of $\Delta$.

Take $\psi=5\pi/6$ and $\phi=2\pi/3$. For $|d|\le1$ and $|\arg d|\le\psi$, \eqref{moving} gives $|D(1-d)|\le M$. Set $x+it=\log(d/R)$, $x\le0$, $0\le t\le\psi$. The harmonic function
\[
 b(x,t)=1-\frac{t}{\psi}-\e^{x/2}\frac{\cos((t-\psi/2)/2)}{\cos(\psi/4)}
\]
is at most one on $t=0$ and nonpositive on $t=\psi$ and $x=0$. Hence
$\log(|D(1-d)|/M)\le b(x,t)\log(\Delta/M)$ by the subharmonic maximum principle. For the unbounded end subtract $\epsilon\e^{-x/2}\cos(t/2)$ from the difference of the two sides before using finite rectangles, then send $\epsilon$ to zero. If $\Delta=0$, use the identity theorem. For $|d|\le R/400$ and $t\le\phi$, $b\ge1/10$. Reflection gives the lower sector as well.

On the long arc of Section~\ref{sec:transfer}, $|s|=\sqrt3$, $1\le|w|\le\sqrt3$ and $\Re w\ge|w|/2$. Thus $|(w-1)/(w+1)|^2\le3/5$ and Schwarz--Pick at $1$ yields the same bound $M$. On the rays $|s|^2=1+r+r^2$, hence $|s|^{-N-1}\le\e^{-Nr/4}$. For the coefficient of $D/(1-s)$ the small arc costs at most $8M^{9/10}\Delta^{1/10}$ since $(1-1/N)^{-N-1}\le8$. The two near segments cost at most $(4/\pi)M^{9/10}\Delta^{1/10}$ using $\dd r/r\le N\,\dd r$. The two far segments cost at most $(4/\pi)M\e^{-NR/1600}$ and the long arc at most $M3^{-N/2}$.
\end{proof}

\section{Finite-volume proof and verification}

\subsection{The disk argument used in the formalization}
For completeness, here is the elementary edge induction used to implement the classical Lee--Yang nonvanishing statement in Section~2. It also specifies the normalization in the formal proof. The partition polynomial of uncoupled spins is $\prod_j(1+z_j)$. Fix all activities except two in the open unit disk and write the polynomial before adding their bond as
\[
 P(z,v)=U+Vz+Wv+Dzv .
\]
Assume nonvanishing in the open bidisk. Adding the bond and dividing by its aligned weight replaces $V,W$ by $tV,tW$, with $t=\e^{-2K_e}\in[0,1]$. For $|z|<1$ put
\[
 f(t)=|U+tzV|^2-|tW+zD|^2,\quad
 a=|U|^2-|zD|^2,\quad b=|zV|^2-|W|^2 .
\]
The absence of a zero in $v$ gives $f(1)\ge0$. Averaging the inequalities for $z$ and $-z$ gives $a+b\ge0$. Interchanging the variables gives $|U|^2+|zW|^2\ge |V|^2+|zD|^2$, hence $a-b\ge0$. Consequently $a-tb\ge0$ and
\[
 f(t)=t f(1)+(1-t)(a-tb)\ge0 .
\]
The constant term $U+tzV=P(tz,0)$ is nonzero. The new polynomial therefore has no zero for $|v|<1$. Inducting over the bonds proves the assertion, including for nonuniform ferromagnetic couplings.

\subsection{Checks and scope}

The proof uses no fit to critical data. As finite checks we evaluated the marked recursion independently of \eqref{derivative} and compared all coefficients in $y$ through order nine in $s/4$ on the cubic lattice. We also verified the chain formula through order nine and compared five marked products with exhaustive enumeration on a twelve-cycle through order six. These are consistency checks on normalization and on the coefficient algorithm.

For the signs in \eqref{signs} we also tested nine finite graphs on up to eight sites. We enumerated 79,632 ordered pairs of configurations and checked the triangular identities after clearing denominators. An independent bond expansion checked 532 single-copy marked numerators. Through degree 20 in $s$, exact arithmetic verified the three signs for 266, 890 and 792,100 respective instances, grouping equal truncated coefficient vectors in the last test. A separate enumeration compared the component sums for $W$ and $H$ with the two-copy spin sums as polynomials in $z$ after clearing denominators. All 1,156 identities held in every degree on these nine graphs.

The Lean~4 theorem \texttt{LocalSpin.Cubic.theorem\_one} proves Theorem~\ref{main} from explicit real-field hypotheses. These are convergence of plus-boundary Gibbs expectations, spin reversal at nonzero field, stochastic ordering with translation-invariant one-site marginals, and the continuity, field monotonicity, zero-field limit and saturation properties of the magnetization used in Section~\ref{sec:transfer}. In particular, continuity of $m_+$ at $K_c$ is an input.

The formal proof uses expanding plus-boundary boxes. At positive field they have the same limit as periodic boxes by uniqueness. Exchanging two configurations across a vacant shell proves stabilization and gives a finite algorithm for $C_{A,n}$. The proof uses the Vitali--Porter theorem from the \href{https://github.com/phasetr/ising-model/tree/bb1a2dd19c8b70f33201daf130729ddb4790b66f}{\texttt{phasetr/ising-model} library} twice. Cauchy estimates on concentric circles give \eqref{transfer} in place of contour deformation. The formalization does not construct infinite-volume Gibbs states.

The Lean theorem \texttt{LocalSpin.Cubic.theorem\_nine} establishes all conclusions of Theorem~\ref{abs} with a larger effective constant. In addition to the inputs for Theorem~\ref{main}, it takes finite replica representations at each order, the component and differentiation identities with Hou's two coefficient signs for $R_D,F_i$, ordered partitions of the marks with the coloring rule and pair bounds, nonnegativity of $m_+$ and pair clustering. The identification of the finite representations with the Gibbs model is part of these inputs. Lean proves the sign average, all three inequalities in \eqref{signs}, the expansion and inversion of \eqref{triang}, the weighted estimates, both lower bounds and uniform decay of the absolute tails. It uses no endpoint summability assumption.

Lean also verifies the pattern approximation in Section~9 from the hypotheses of Theorem~\ref{main}. For the phase test, \texttt{LocalSpin.Cubic.critical\_limit} derives the logarithmic limit from the uniform pair expansion \eqref{offcrit} and explicit real-field inputs. These include the phases of the magnetization, odd-spin symmetry below $K_c$, convergence of pair expectations, translation invariance, the covariance formula for the right derivative and Griffiths' inequalities. Theorem~\ref{away} including the sharp subcritical rate, Theorem~\ref{integrated}, Corollary~\ref{tv}, the comparisons following Theorem~\ref{abs} and Corollary~\ref{ratescor} remain written proofs. Lean proves the six-neighbour bound from finite Gibbs weights, the grid error and the passage to the limit.

\section{Outlook}

Theorem~\ref{main} gives access to the full joint law of any bounded number of spins, however far apart. The probability of a pattern $\tau\in\{-1,1\}^A$ is
\[
  \Pr(\sigma_i=\tau_i\ \text{for all }i\in A)
    =2^{-|A|}\sum_{B\subseteq A} G_B(K,h)\prod_{i\in B}\tau_i ,
\]
as follows by expanding $\prod_{i\in A}(1+\tau_i\sigma_i)/2^{|A|}$. Replacing each moment by its signed approximation from Theorem~\ref{main} gives an absolute error at most the largest moment error. Thus one truncation controls every pattern, even at criticality, although the approximants can be signed. The corresponding question for the susceptibility is harder because it involves a sum of connected correlations over all separations. Uniform absolute errors alone cannot justify that sum.

\paragraph{Reading the phase from a pair.}
Li, Li, Qi and Sun \cite[Theorems 8.1--8.2]{LLQS} recover the critical temperature from pressure coefficients. Hou \cite{HouI} gives two-sided estimates using a magnetization coefficient. Theorem~\ref{away} gives a related test using the full correlation of any two distinct sites, even if the pair $B_n=\{i_n,j_n\}$ varies with $n$. For each fixed coupling away from the transition,
\[
  -n^2 c_{B_n,n}(K)\longrightarrow
  \begin{cases}
     0 & K<K_c,\\
     +\infty & K>K_c .
  \end{cases}
\]
Indeed, conditioning on all spins except $i$ gives $|G_{\{i,j\}}(K,0)|\le\tanh(6K)$. For $K>K_c$ the contribution at $i$ in the proof of Theorem~\ref{away} therefore bounds the field derivative below by $m_+(K)(1-\tanh(6K))>0$, uniformly in the pair. Below $K_c$ the derivative vanishes by spin symmetry. After multiplication by $n^2$ the error in \eqref{offcrit} is $O_K(n^{-1/2})$ in both phases, uniformly over pairs. The connected correlation would fail this test when the distance is at least $n$, by Section~\ref{sec:transfer}.

This test gives a limit for $y_c=\e^{-4K_c}$. Choose one pair per order, independently of $y$. With $q_n(y)=4^{-n}C_{B_n,n}(y)$, set
\[
 Y_n=\frac1{n^2}\#\{j\in\{1,\ldots,n^2\}\mid n^2 q_n(j/n^2)<-1\}.
 \qquad Y_n\longrightarrow y_c .
\]
On $0<y<1$ the indicator of $n^2 q_n(y)<-1$ tends to that of $y<y_c$ except possibly at $y_c$. Its integral tends to $y_c$ by dominated convergence. The right-endpoint grid differs from this integral by at most $3/n$, since only half-open cells containing a root of $1+n^2 q_n$ can contribute an error and the degree is at most $3n$. A constant polynomial gives no grid error. Since $y_c>0$, eventually $Y_n>0$ and $-\tfrac14\log Y_n\to K_c$.

The grid estimate controls only discretization. For nearest neighbours at order 23, the test selects precisely $187\le j\le352$. Thus $Y_{23}=166/529$ and $-\tfrac14\log Y_{23}\simeq0.290$. Every initial segment of the grid differs from this block in at least 166 places. The asymptotics at fixed $K$ give no rate as $K$ approaches $K_c$. An explicit bound on the measure in $y$ of the misclassified set would turn this limit into certified estimates of $K_c$.

\paragraph{Contributions and AI disclosure.}
K. H\"ubner directed the project. OpenAI Codex was used extensively to develop arguments, search for prior work, draft and revise the text, implement Lean proofs and run internal checks. This manuscript is primarily AI-generated. Internal checks do not constitute independent peer review.

\end{document}